\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The union of two intersecting strictly informative groves is a grove}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\file}[1]{\texttt{#1}}

\title[Unions of strictly informative groves]{The union of two intersecting strictly informative groves is a grove}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A set of groups of species is called a grove if it has the following property. However the groups are divided into parts, their
evolutionary trees together can determine the relationship of three species that no part contains, if there are three such species
at all. An\'e, Eulenstein, Piaggio-Talice and Sanderson introduced groves in 2009 and conjectured that the union of two groves
with a common member is a grove. Fischer showed that this is false, because the definition admits cases without any new
information, and conjectured that it is true for strictly informative groves. We prove this. It is enough that the two groves have
two species in common, and one common species is not enough. The proof rests on a description of all sets of three species that
can be resolved at all: such a set has to lie in a set $D$ of species for which one can choose $|D|-2$ triples, each inside $D$
and inside one of the groups, such that any $k\ge1$ of them contain together at least $k+2$ species. This connects groves with
the thin sets of Huber, Moulton and Steel and with a matroid, and it gives a simple test for strictly informative groves. The main
tools are the graph of Aho, Sagiv, Szymanski and Ullman and a theorem of Lov\'asz on hypergraphs.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Trees and what they say about three species}

Biologists often have incomplete data. One gene was sequenced for the species $1,2,3$, another one for the
species $2,3,4$. Each gene gives a tree for its own species, and the trees are then put together. Groves are about the
question which groups of species can tell something new in this way.

All trees in this paper are rooted and binary, and their leaves have different labels, which we call \emph{taxa}. So a tree has a
vertex at the top, the root, every vertex that is not a leaf has exactly two children, and the taxa are at the bottom. A single leaf
is also a tree. If $X$ is a nonempty set of leaves of a tree $T$, then $T|X$ is the tree that $T$ \emph{induces} on $X$: keep only the
leaves in $X$ and the vertices above them, and then remove every vertex that has only one child and join this child to the vertex above, if
there is one. For three taxa $a,b,c$ there are three trees, $ab|c$, $ac|b$ and $bc|a$. In $ab|c$ the taxa $a$ and $b$ are the closer relatives:
their lowest common ancestor lies strictly below the lowest common ancestor of $a$ and $c$, which is also the one of $b$ and $c$. A tree $T$
\emph{displays} a tree on $X$ if $T|X$ is this tree. A tree is determined by the trees that it induces on three leaves.

A \emph{taxon set} is a finite nonempty set of taxa. Let $\cS$ be a finite set of taxon sets. We call them the \emph{members} of $\cS$, and
$\LL(\cS)$ is their union. A \emph{topology assignment} on $\cS$ gives a tree $T_X$ with leaf set $X$ for every member $X$ of $\cS$, in such a
way that there is a tree $T$ with leaf set $\LL(\cS)$ and with $T|X=T_X$ for all $X\in\cS$. Every such $T$ is called a \emph{supertree} of the
assignment. The assignment \emph{resolves} a set $\{x,y,z\}$ of three taxa if all its supertrees induce the same tree on $\{x,y,z\}$. We say
that $\{x,y,z\}$ is \emph{resolvable} by $\cS$ if some topology assignment on $\cS$ resolves it. We write $123$ for the set $\{1,2,3\}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.8cm,thick]
\begin{scope}
\draw (0,0) -- (1,1.5) -- (2,0);
\draw (1,0) -- (0.5,0.75);
\node[below] at (0,0) {$1$};
\node[below] at (1,0) {$2$};
\node[below] at (2,0) {$3$};
\end{scope}
\begin{scope}[shift={(4,0)}]
\draw (0,0) -- (1,1.5) -- (2,0);
\draw (1,0) -- (0.5,0.75);
\node[below] at (0,0) {$2$};
\node[below] at (1,0) {$3$};
\node[below] at (2,0) {$4$};
\end{scope}
\begin{scope}[shift={(9,0)}]
\draw (0,0) -- (1.5,2.25) -- (3,0);
\draw (1,0) -- (0.5,0.75);
\draw (2,0) -- (1,1.5);
\node[below] at (0,0) {$1$};
\node[below] at (1,0) {$2$};
\node[below] at (2,0) {$3$};
\node[below] at (3,0) {$4$};
\end{scope}
\end{tikzpicture}
\caption{The trees $12|3$ and $23|4$ on the left fit together in only one way, shown on the right. So this topology assignment on
$\{123,234\}$ resolves the sets $124$ and $134$, although neither of them is contained in a member.}\label{fig}
\end{figure}

\subsection{Groves}

Let $\cS=\cS_1\cup\dots\cup\cS_k$ be a partition of $\cS$ into $k\ge2$ disjoint nonempty blocks. A \emph{cross triple} of the partition is a set
of three taxa in $\LL(\cS)$ that is contained in none of the sets $\LL(\cS_1),\dots,\LL(\cS_k)$. So nobody who has the data of one block only
can have a tree that contains all three taxa. The first of the following notions is from \cite{AEPS}, the second one from \cite{F}, and we
quote both from \cite{F}.

\begin{itemize}
\item $\cS$ is a \emph{grove} if for every partition of $\cS$ there is no cross triple or at least one cross triple is resolvable by $\cS$.
\item $\cS$ is a \emph{strictly informative grove} if for every partition of $\cS$ at least one cross triple is resolvable by $\cS$.
\end{itemize}

The definition in \cite{F} does not say that a partition has at least two blocks, but nothing else can be meant, since a partition with one
block has no cross triple. A set with one member has no partition, so it is a strictly informative grove in a trivial way. Figure~\ref{fig}
shows that $\{123,234\}$ is a strictly informative grove. Two groves are said to \emph{intersect} if they have a member in common.

An\'e, Eulenstein, Piaggio-Talice and Sanderson conjectured that the union of two intersecting groves is always a grove. This would mean
that the maximal groves in a database are disjoint. The conjecture was on the list of open phylogenetic problems of the Isaac Newton
Institute in 2007, as reported in \cite{F}. Fischer \cite[Proposition 3.9]{F} found that it is false. For example, $\{123,1\}$ and $\{145,1\}$
are groves, because there are no cross triples, but their union is not a grove. Fischer also considered groves for which at least one
partition has a resolvable cross triple. They do not behave better \cite[Proposition 3.11]{F}. For strictly informative groves there was
no counterexample.

\begin{conjecture}[Fischer {\cite[Conjecture 3.13]{F}}]\label{conj}
The union of two intersecting strictly informative groves is a grove.
\end{conjecture}

The union need not be strictly informative, by the example $\{123,234\}$ and $\{123,134\}$ in \cite[Proposition 3.12]{F}.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $\cS$ and $\cS'$ be strictly informative groves with at least two members each, and let $\LL(\cS)$ and $\LL(\cS')$ have at least two
common taxa. Then $\cS\cup\cS'$ is a grove. More precisely, every set of three taxa in $\LL(\cS\cup\cS')$ is resolvable by $\cS\cup\cS'$.
\end{theorem}

Conjecture~\ref{conj} follows. Let $X$ be a common member. If one of the two groves has no other member, then the union is the other grove.
Otherwise $X$ has at least three taxa by Lemma~\ref{lem:SIG} below, and Theorem~\ref{thm:main} applies. One common taxon is not enough: see
Section~\ref{sec:examples}.

The proof uses a description of all resolvable sets. For a set $Q$ of three-element sets let $V(Q)$ be the union of its elements. Following
Huber, Moulton and Steel \cite{HMS} we call $Q$ \emph{thin} if
\begin{equation}\label{eq:thin}
  |V(Q')|\ge|Q'|+2\qquad\text{for every nonempty subset $Q'$ of $Q$.}
\end{equation}
We call $Q$ \emph{tight} if it is nonempty and thin and $|V(Q)|=|Q|+2$. A single three-element set is tight. Let $\EE(\cS)$ be the
set of all three-element sets that are contained in a member of $\cS$.

\begin{theorem}\label{thm:char}
A set $\{x,y,z\}$ of three taxa is resolvable by $\cS$ if and only if $\EE(\cS)$ has a tight subset $Q$ such that $x,y,z\in V(Q)$.
\end{theorem}

The number $2$ can be motivated as follows. A tree with $d$ leaves has $d-2$ vertices that are neither a leaf nor the root, and one induced tree
$ab|c$ can fix the place of at most one of them. The theorem says that nothing more than counting is needed.

\begin{theorem}\label{thm:test}
Let $\cS$ have at least two members. Then $\cS$ is a strictly informative grove if and only if
\begin{enumerate}
\item[(i)] every member of $\cS$ has a taxon that lies in no other member, and
\item[(ii)] $\EE(\cS)$ has a tight subset $Q$ with $V(Q)=\LL(\cS)$.
\end{enumerate}
In this case there is one topology assignment on $\cS$ that resolves a cross triple for every partition of $\cS$.
\end{theorem}

\subsection{Earlier work}

Rooted triples have been used since the algorithm of Aho, Sagiv, Szymanski and Ullman \cite{ASSU}, and Bryant and Steel \cite{BS} studied
what a set of them implies. Condition \eqref{eq:thin} was studied by Dress and Steel \cite{DS}, who showed that it holds if and only if
some tree without a root has different medians for the elements of $Q$. Huber, Moulton and Steel \cite[Theorem 1]{HMS} proved that $Q$ is
thin if and only if every choice of one tree for each element of $Q$ can be displayed by one tree. One direction of this is our
Lemma~\ref{lem:thin}. It also follows from a theorem of Gr\"unewald \cite{G} on trees without a root. At the end of \cite{HMS} the authors ask for
connections between thin sets and matroids. Theorem~\ref{thm:char} is one: the thin sets of triples are the independent sets of a matroid,
and the resolvable sets are the closure of $\EE(\cS)$ in it, see the end of Section~\ref{sec:classes}. A different matroid, for a fixed set of
trees with three leaves, was found by Seemann and Hellmuth \cite{SH}. Groves have to be distinguished from \emph{decisive} families of
taxon sets \cite{SS}, for which every topology assignment has only one supertree.

\section{Trees with three leaves}

Let $R$ be a set of trees of the form $ab|c$ with leaves in a finite set $L$. For $D\subseteq L$ let $G(R,D)$ be the graph with vertex set $D$ in
which $a$ and $b$ are joined by an edge whenever $R$ contains a tree $ab|c$ with $a,b,c\in D$. We say that a tree displays $R$ if it
displays all elements of $R$.

\begin{lemma}\label{lem:graph}
\begin{enumerate}
\item[(a)] There is a tree with leaf set $L$ that displays $R$ if and only if $G(R,D)$ is disconnected for every $D\subseteq L$ with $|D|\ge2$.
\item[(b)] Suppose that some tree with leaf set $L$ displays $R$ and that $G(R,D)$ has exactly two components. If $\{x,y,z\}\subseteq D$ meets
both of them, then all trees with leaf set $L$ that display $R$ induce the same tree on $\{x,y,z\}$.
\item[(c)] Suppose that some tree with leaf set $L$ displays $R$ and that all of these trees induce the same tree on $\{x,y,z\}\subseteq L$. Then there
is a set $D\subseteq L$ with $x,y,z\in D$ such that $G(R,D)$ has exactly two components.
\end{enumerate}
\end{lemma}

Part (a) is from \cite{ASSU} and \cite[Theorem 2]{BS}. Parts (b) and (c) are known too: according to \cite{SH} they are in the thesis of
D. Bryant of 1997. We give the short proofs.

\begin{proof}
(a) Let $T$ display $R$, let $|D|\ge2$, and let $v$ be the lowest vertex of $T$ that is above all of $D$. The two children of $v$ split $D$ into two
nonempty parts. Consider an edge $ab$ of $G(R,D)$ that comes from $ab|c$ with $c\in D$. The lowest common ancestor of $a$ and $c$ is $v$ or lies
below $v$, and the one of $a$ and $b$ lies strictly below it. So it is not $v$, and $a$ and $b$ are in the same part of $D$. Hence there is no edge
between the two parts.

For the other direction we use induction on $|L|$. The case $|L|=1$ is clear. Let $|L|\ge2$. Since $G(R,L)$ is disconnected, $L$ is the disjoint
union of nonempty sets $L_1$ and $L_2$ without edges between them. By induction there are trees $T_i$ with leaf set $L_i$ that display the
elements of $R$ that have all leaves in $L_i$, for $i=1,2$. Join $T_1$ and $T_2$ under a new root. For $ab|c\in R$ the taxa $a$ and $b$ lie in the same
set $L_i$. If $c\in L_i$, then $T_i$ displays $ab|c$. If $c\notin L_i$, then the new tree displays $ab|c$ because its root is the lowest common
ancestor of $a$ and $c$, but not of $a$ and $b$.

(b) Let $T$ display $R$, and let $v$ be as in the proof of (a). The two parts of $D$ have no edges between them, so they are unions of components,
and so they are the two components. Two of the taxa $x,y,z$ are in one component, say $x$ and $y$, and $z$ is in the other one. Then the lowest
common ancestor of $x$ and $y$ lies strictly below $v$, which is the one of $x$ and $z$. So $T$ induces $xy|z$, for every $T$.

(c) We may suppose that all of these trees induce $xy|z$. Then no tree with leaf set $L$ displays $R$ and $xz|y$. By (a) there is a set
$D$ such that the graph for $R$ together with $xz|y$ is connected on $D$, while $G(R,D)$ is disconnected. So $xz|y$ must contribute an edge. This
means that $x,y,z\in D$ and that the edge $xz$ joins the components of $G(R,D)$ to a connected graph. So there are exactly two components.
\end{proof}

\begin{lemma}\label{lem:thin}
Let $Q$ be a thin set of three-element subsets of $L$, and choose for every $e\in Q$ one of the three trees with leaf set $e$. Then there is a tree with
leaf set $L$ that displays all chosen trees.
\end{lemma}

\begin{proof}
Let $R$ be the set of the chosen trees, and let $|D|\ge2$. Every edge of $G(R,D)$ comes from an element of $Q$ that is contained in $D$. Let $Q'$ be the
set of these elements. If $Q'$ is empty, then $G(R,D)$ has no edge. Otherwise it has at most $|Q'|\le|V(Q')|-2\le|D|-2$ edges. A connected graph
on $D$ has at least $|D|-1$ edges. So $G(R,D)$ is disconnected, and Lemma~\ref{lem:graph}(a) applies.
\end{proof}

\section{Proof of Theorem \ref{thm:char}}

The next lemma is a special case of a theorem of Lov\'asz \cite{L}, see also \cite[Theorem 1.3.8]{LP}. We include a proof for this case.

\begin{lemma}\label{lem:pairs}
Let $Q$ be tight and let $x$ and $z$ be different elements of $V(Q)$. Then one can choose a two-element subset $p(e)$ of every $e\in Q$ such that the
graph with vertex set $V(Q)$ and edges $p(e)$, $e\in Q$, has exactly two components, one with $x$ and one with $z$.
\end{lemma}

\begin{proof}
Let $J$ be the set $Q$ together with one more index $*$, and let $f_*=\{x,z\}$. We consider families of subsets $f_e\subseteq e$, one for every
$e\in Q$, and write $F(A)$ for the union of the sets $f_i$ with $i\in A$, for $A\subseteq J$. We are interested in the condition
\begin{equation}\label{eq:hall}
  |F(A)|\ge|A|+1\qquad\text{for every nonempty }A\subseteq J.
\end{equation}
The family $f_e=e$ satisfies it: if $A$ does not contain $*$, then $F(A)=V(A)$ has at least $|A|+2$ elements by \eqref{eq:thin}. If $A=\{*\}$, there
are two elements. If $A$ consists of $*$ and a nonempty set $A'\subseteq Q$, there are at least $|A'|+2=|A|+1$ elements.

Among all families with \eqref{eq:hall} we take one for which the sum of all $|f_e|$ is as small as possible. By \eqref{eq:hall} for $A=\{e\}$, every $f_e$
has at least two elements. We claim that it has exactly two. Suppose that $f_e=\{p,q,r\}$ has three elements. By the choice of the family,
\eqref{eq:hall} becomes false if $f_e$ is replaced by $\{q,r\}$, and it can only become false for sets that contain $e$. So there is a set
$A_p\subseteq J\setminus\{e\}$ such that $B_p=F(A_p)\cup\{q,r\}$ has at most $|A_p|+1$ elements. In the same way there is a set
$A_q\subseteq J\setminus\{e\}$ such that $B_q=F(A_q)\cup\{p,r\}$ has at most $|A_q|+1$ elements. The set $B_p\cup B_q$ contains
$F(A_p\cup A_q\cup\{e\})$, so it has at least $|A_p\cup A_q|+2$ elements by \eqref{eq:hall}. The set $B_p\cap B_q$ contains $F(A_p\cap A_q)$ and $r$,
so it has at least $|A_p\cap A_q|+1$ elements, by \eqref{eq:hall} if $A_p\cap A_q$ is not empty, and because of $r$ if it is empty. We add up and
get
\[
  |B_p|+|B_q|=|B_p\cup B_q|+|B_p\cap B_q|\ge|A_p\cup A_q|+|A_p\cap A_q|+3=|A_p|+|A_q|+3 .
\]
But $|B_p|+|B_q|\le|A_p|+|A_q|+2$, a contradiction. This proves the claim.

Let $p(e)=f_e$. By \eqref{eq:hall} the pairs $p(e)$, $e\in Q$, and $\{x,z\}$ are all different, since two equal pairs have a union with only two
elements. They contain no cycle, since a cycle with $m$ edges has only $m$ vertices. So they are the edges of a forest on $V(Q)$. The forest has
$|Q|+1=|V(Q)|-1$ edges, so it is a spanning tree. If we remove the edge $xz$, two components remain, one with $x$ and one with $z$.
\end{proof}

\begin{proposition}\label{prop:suff}
Let $Q$ be a tight subset of $\EE(\cS)$, and let $x$ and $z$ be different elements of $V(Q)$. Then there are a topology assignment on $\cS$ and a
partition of $V(Q)$ into two sets $C_1\ni x$ and $C_2\ni z$ such that the assignment resolves every set of three taxa in $V(Q)$ that
meets both $C_1$ and $C_2$.
\end{proposition}

\begin{proof}
Put $D=V(Q)$ and take the pairs $p(e)$ of Lemma~\ref{lem:pairs}. For $e=\{a,b,c\}$ in $Q$ with $p(e)=\{a,b\}$ we choose the tree $ab|c$. Let $R$ be
the set of these trees. By Lemma~\ref{lem:thin} there is a tree $T$ with leaf set $\LL(\cS)$ that displays $R$. We take the topology assignment
$T_X=T|X$ for $X\in\cS$. Let $T'$ be one of its supertrees. Every $e\in Q$ is contained in a member $X$, so $T'|e=(T|X)|e=T|e$. Hence every supertree
displays $R$. All $e\in Q$ are contained in $D$, so the edges of $G(R,D)$ are exactly the pairs $p(e)$. By Lemma~\ref{lem:pairs} this graph
has two components $C_1\ni x$ and $C_2\ni z$, and Lemma~\ref{lem:graph}(b) gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:char}]
If $Q$ is a tight subset of $\EE(\cS)$ with $x,y,z\in V(Q)$, then Proposition~\ref{prop:suff} for $x$ and $z$ gives a topology assignment that
resolves $\{x,y,z\}$, no matter in which of the two sets $y$ is.

Now let a topology assignment on $\cS$ resolve $\{x,y,z\}$. Let $T$ be one of its supertrees, and let $R$ be the set of the trees $T|e$ for
$e\in\EE(\cS)$. Since a tree is determined by the trees that it induces on three leaves, a tree with leaf set $\LL(\cS)$ displays $R$ if and only if
it is a supertree of the assignment. So Lemma~\ref{lem:graph}(c) gives a set $D$ with $x,y,z\in D$ such that $G(R,D)$ has exactly two components. Let
$F$ be a set of edges of $G(R,D)$ that forms a forest with the same two components. Then $|F|=|D|-2\ge1$. For every edge $f=ab$ in $F$ we
choose a tree $ab|c$ in $R$ with $c\in D$ and put $q(f)=\{a,b,c\}$. This is an element of $\EE(\cS)$. It determines $f$, because $R$ contains only one
tree with leaf set $q(f)$. So the set $Q$ of all $q(f)$ with $f\in F$ has $|D|-2$ elements.

We show that $Q$ is thin. Let $Q'$ be a nonempty subset and $D'=V(Q')$. The $|Q'|$ edges $f$ with $q(f)\in Q'$ belong to $G(R,D')$ and
form a forest on $D'$. By Lemma~\ref{lem:graph}(a) the graph $G(R,D')$ is disconnected, so this forest is not a spanning tree of $D'$, and it
has at most $|D'|-2$ edges. This is \eqref{eq:thin}. For $Q'=Q$ we get $|D|-2\le|V(Q)|-2$. Since $V(Q)\subseteq D$, this gives $V(Q)=D$. So $Q$ is
tight and $x,y,z\in V(Q)$.
\end{proof}

\section{The classes of a family of taxon sets}\label{sec:classes}

Suppose that $\EE(\cS)$ is not empty. Let $I$ be a maximal thin subset of $\EE(\cS)$, let $M_1,\dots,M_r$ be the maximal tight subsets of $I$, both
with respect to inclusion, and let $V_i=V(M_i)$. We call $V_1,\dots,V_r$ the \emph{classes} of $\cS$.

\begin{lemma}\label{lem:classes}
\begin{enumerate}
\item[(a)] Two different classes $V_i$ and $V_j$ have at most one common taxon.
\item[(b)] Every $e\in\EE(\cS)$ is contained in exactly one class.
\item[(c)] If $Q$ is a tight subset of $\EE(\cS)$, then $V(Q)$ is contained in one class.
\item[(d)] A set of three taxa is resolvable by $\cS$ if and only if it is contained in a class. If all three-element subsets of a set $X$ with
$|X|\ge3$ are resolvable, then $X$ is contained in one class.
\item[(e)] Every member of $\cS$ with at least three taxa is contained in exactly one class, and every class is the union of the members with at
least three taxa that it contains.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M$ and $M'$ be tight subsets of $I$ such that $V(M)$ and $V(M')$ have $c\ge2$ common taxa. Then $|M\cap M'|\le c-2$. This is clear if
$M\cap M'$ is empty, and otherwise $|M\cap M'|\le|V(M\cap M')|-2\le c-2$. Hence
\[
  |M\cup M'|\ge(|V(M)|-2)+(|V(M')|-2)-(c-2)=|V(M\cup M')|-2 ,
\]
and equality holds because $I$ is thin. So $M\cup M'$ is tight. For $M=M_i$ and $M'=M_j$ with $i\ne j$ this contradicts the maximality.

(b) If $e\in I$, then $\{e\}$ is tight, so $e$ lies in some $M_i$. Let $e\notin I$. By the choice of $I$, the set $I\cup\{e\}$ is not thin. So it has a
nonempty subset $M'$ with $|M'|\ge|V(M')|-1$. It contains $e$, because $I$ is thin, and $M=M'\setminus\{e\}$ is not empty, because $\{e\}$ is
thin. Now
\[
  |M|=|M'|-1\ge|V(M')|-2\ge|V(M)|-2\ge|M| .
\]
So these numbers are equal, $M$ is tight, and $e\subseteq V(M')=V(M)$, which is contained in a class. Since $e$ has three elements, there is only
one such class by (a).

(c) Let $D=V(Q)$. For every $i$ let $Q_i$ be the set of all $e\in Q$ with $e\subseteq V_i$, let $A$ be the set of all $i$ for which $Q_i$ is not
empty, and let $D_i=V(Q_i)\subseteq V_i$ for $i\in A$. By (b), $Q$ is the disjoint union of the sets $Q_i$, $i\in A$, and so $D$ is the union of the
sets $D_i$. Suppose that $|A|\ge2$. Let $N$ be the union of the sets $M_i$, $i\in A$, and let $W=V(N)$, which is the union of the sets $V_i$, $i\in A$.
The sets $M_i$ are disjoint by (a). The set $N\subseteq I$ is thin, but it is not tight, since it is larger than a maximal tight set. So
$|N|\le|W|-3$. On the other hand, with all sums over $i\in A$,
\begin{align*}
  |N|&=\sum(|V_i|-2)=\sum(|D_i|-2)+\sum|V_i\setminus D_i|\\
     &\ge\sum|Q_i|+\sum|V_i\setminus D_i|=|D|-2+\sum|V_i\setminus D_i|\ge|W|-2 .
\end{align*}
The first inequality holds because $Q$ is thin, and the last one because $W$ is the union of $D$ and the sets $V_i\setminus D_i$. This is a
contradiction. So $A$ has only one element $i$, and $D=D_i\subseteq V_i$.

(d) If the set is resolvable, then it is contained in $V(Q)$ for a tight set $Q\subseteq\EE(\cS)$ by Theorem~\ref{thm:char}, and so in a class by (c). The converse
is Theorem~\ref{thm:char} for $Q=M_i$. For the second statement, let $e$ and $e'$ be three-element subsets of $X$ with two common elements. They are contained in
classes that have two common taxa, so in the same class by (a). By exchanging one element at a time we can get from every three-element subset of $X$ to
every other one. So all of them are contained in the same class.

(e) If a member $X$ has at least three taxa, then all its three-element subsets are in $\EE(\cS)$, and they are contained in the same class by (b) and the
argument in (d). By (a) there is only one class that contains $X$. Every element of $V_i$ lies in some $e\in M_i$, and $e$ is contained in a member $X$ with at least
three taxa. The class that contains $X$ also contains $e$, so it is $V_i$ by (b).
\end{proof}

By (d) and (a) the classes are the maximal sets of at least three taxa in which everything is resolvable. So they do not depend on the choice of $I$.

The proof of (b) is an argument from matroid theory. The thin sets of three-element subsets of a finite set are the independent sets of a
matroid. This is the case $k=1$, $\ell=2$ of the sparse hypergraphs of Streinu and Theran \cite{ST}. In this language $I$ is a basis of $\EE(\cS)$,
and Theorem~\ref{thm:char} says that a set of three taxa is resolvable by $\cS$ if and only if it is in the closure of $\EE(\cS)$. In other
words, a set $e$ of three taxa that does not belong to $I$ is resolvable if and only if $I\cup\{e\}$ is not thin. Indeed, if $I\cup\{e\}$ is not
thin, then $e$ is contained in a class by the argument for (b), which does not use that $e\in\EE(\cS)$. Conversely, if $e\subseteq V_i$ and
$e\notin I$, then $M_i\cup\{e\}$ is not thin.

Whether a set is thin can be decided in polynomial time \cite{HMS,ST}. So a maximal thin set $I$ can be built up step by step, and then all
resolvable sets can be found in polynomial time. One can also decide in polynomial time whether $\cS$ is a strictly informative grove, because
condition (ii) of Theorem~\ref{thm:test} means that $|I|=|\LL(\cS)|-2\ge1$, by Lemma~\ref{lem:classes}(c).

\section{Strictly informative groves}

\begin{lemma}\label{lem:SIG}
Let $\cS$ be a strictly informative grove with at least two members. Then every member has at least three taxa, and $\LL(\cS)$ is the only class of $\cS$.
\end{lemma}

\begin{proof}
If $\EE(\cS)$ is empty, then every tree with leaf set $\LL(\cS)$ is a supertree of every topology assignment, and nothing is resolvable. This is impossible,
because $\cS$ has a partition. So there are classes $V_1,\dots,V_r$ with $r\ge1$. Let $\cS_0$ be the set of the members with at most two taxa, and for
$1\le i\le r$ let $\cS_i$ be the set of the members with at least three taxa that are contained in $V_i$. By Lemma~\ref{lem:classes}(e) the sets
$\cS_0,\dots,\cS_r$ are disjoint, their union is $\cS$, and $\LL(\cS_i)=V_i$ for $i\ge1$. In particular $\cS_1,\dots,\cS_r$ are not empty. Suppose
that at least two of the sets $\cS_0,\dots,\cS_r$ are not empty. Then these form a partition of $\cS$. By Lemma~\ref{lem:classes}(d) every resolvable set of
three taxa is contained in some $V_i=\LL(\cS_i)$, so it is not a cross triple. This contradicts the assumption. So $r=1$ and $\cS_0$ is empty, and
$\LL(\cS)=\LL(\cS_1)=V_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\cU=\cS\cup\cS'$. By Lemmas~\ref{lem:SIG} and~\ref{lem:classes}(d) all three-element subsets of $\LL(\cS)$ are resolvable by $\cS$. They are also
resolvable by $\cU$. To see this, let a topology assignment on $\cS$ resolve such a set. Take one of its supertrees and add the taxa of
$\LL(\cU)$ that are missing in it in any way. This gives a tree $T$ with leaf set $\LL(\cU)$, and we take the topology assignment $T_Y=T|Y$ for
$Y\in\cU$. If $T'$ is one of its supertrees, then $T'|\LL(\cS)$ is a supertree of the assignment on $\cS$. So the new assignment resolves the set
too. The same holds for $\cS'$.

By Lemma~\ref{lem:classes}(d) for $\cU$, the set $\LL(\cS)$ is contained in one class of $\cU$, and $\LL(\cS')$ is contained in one class of $\cU$. These two
classes have at least two common taxa, so they are equal by Lemma~\ref{lem:classes}(a). Hence $\LL(\cU)$ is a class of $\cU$, and all three-element
subsets of $\LL(\cU)$ are resolvable by $\cU$. In particular every cross triple of every partition of $\cU$ is resolvable, so $\cU$ is a grove.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:test}]
Let $\cS$ be a strictly informative grove. For a member $X$ the partition into $\{X\}$ and $\cS\setminus\{X\}$ has a cross triple. It is not contained in
$\LL(\cS\setminus\{X\})$, so $X$ has a taxon that lies in no other member. This is (i). By Lemma~\ref{lem:SIG} the only class of $\cS$ is
$V(M_1)=\LL(\cS)$, and $M_1$ is tight. This is (ii).

Now suppose that (i) and (ii) hold. Take any two different taxa in $\LL(\cS)=V(Q)$, and let $C_1$, $C_2$ and the topology assignment be as in
Proposition~\ref{prop:suff} for them. For any partition of $\cS$ let $X$ and $Y$ be members in different blocks, and let $p\in X$ and
$q\in Y$ be taxa that lie in no other member. If $p$ and $q$ are in different sets $C_i$, let $w$ be any third taxon. If they are in the same
set $C_i$, let $w$ be a taxon in the other one. Then $\{p,q,w\}$ meets both $C_1$ and $C_2$, so the assignment resolves it. It is a cross
triple, because only the block of $X$ contains $p$ and only the block of $Y$ contains $q$. The assignment does not depend on the partition.
\end{proof}

In the situation of Theorem~\ref{thm:main} the set $\LL(\cU)$ is a class of $\cU=\cS\cup\cS'$, so $\cU$ satisfies (ii). Hence $\cU$ is a
strictly informative grove if and only if every member of $\cU$ has a taxon that lies in no other member of $\cU$.

\section{Examples}\label{sec:examples}

\subsection{One common taxon is not enough}
The groves $\{123,234\}$ and $\{456,567\}$ are strictly informative and have only the taxon $4$ in common. The partition of their union
$\cU=\{123,234,456,567\}$ into these two groves has cross triples, for example $125$. We have $\EE(\cU)=\cU$, and this set is thin: two of its
elements have at least $4$ taxa together, three of them have at least $6$, and all four have $7$. By these numbers the tight subsets are the single sets and
the two groves, because two elements that do not belong to the same grove have at least $5$ taxa together. So the classes are $1234$ and $4567$, and no
cross triple of this partition is resolvable. Hence $\cU$ is not a grove. It was known that nothing can be resolved between two blocks with at most
one common taxon \cite[Lemma 3.3]{F}.

\subsection{Overlaps in single taxa}
Let $\cS=\{123,145,246,356\}$. Any two members have exactly one taxon in common, a different one for each of the six pairs. By a result of
\cite{AEPS} that is quoted in \cite[Section 3.3]{F}, such a family is a grove. In our terms $\EE(\cS)=\cS$ is tight with $V(\cS)=\{1,\dots,6\}$, because
two members have five taxa together and three members have six. So all $20$ sets of three taxa are resolvable. But no member has a taxon of its
own, so $\cS$ is not strictly informative by Theorem~\ref{thm:test}.

\subsection{A correction}
Fischer calls $\cS$ a \emph{2-overlap grove} if the graph on $\cS$ in which two members with at least two common taxa are joined is connected. Remark 3.19 of \cite{F}
says that a strictly informative grove need not be a 2-overlap grove and gives the example $\{236,145,2457\}$. This family is not strictly
informative. In the partition into $\{236\}$ and $\{145,2457\}$ the two blocks have only the taxon $2$ in common, so no cross triple is resolvable. In our
terms the classes are $236$ and $12457$. The statement itself is right, and an example is
\[
  \{125,\,1346,\,2347\} .
\]
It is not a 2-overlap grove, because $125$ has only one common taxon with each of the two others. The taxa $5$, $6$ and $7$ lie in one
member each. In the order $134,146,234,247,125$ every one of these five sets after the first brings exactly one new taxon. So any $k\ge1$ of
them have at least $3+(k-1)$ taxa together, all five have seven, and they form a tight set with all taxa. By Theorem~\ref{thm:test} the
family is a strictly informative grove.

This can also be seen directly. Take a tree in which $1$ and $6$ are the closest relatives, and to which $3$, then $4$, then the pair of $2$
and $7$, and finally $5$ are joined in this order, and consider the topology assignment that it induces. Its supertrees display $36|4$ and
$34|7$, and so $36|7$, and $367$ is a cross triple if $1346$ and $2347$ are in different blocks. They also display $13|4$, $34|2$ and $12|5$,
and so $13|2$ and $13|5$, and $135$ is a cross triple of the partition into $\{125\}$ and $\{1346,2347\}$. Every partition is of one of these two kinds.

\section{Programs}

Two programs accompany this paper as ancillary files. They are written in Python and need no other packages. No proof depends on them. The program
\file{verify.py} follows the definitions literally: it lists all trees with the given taxa, groups them by the topology assignment that they
induce, and goes through all partitions. For all strictly informative groves with $4$ and $5$ taxa, and up to a renaming of the taxa with $6$ taxa, it
checks that the union of two of them with a common member is a grove, it tests Theorem~\ref{thm:main} for pairs with two common taxa and Theorem~\ref{thm:test} for all
these families, and it checks the examples of Section~\ref{sec:examples}. The program \file{second\_check.py} shares no code with the first one. It compares
Theorem~\ref{thm:char} and the classes with a test of resolvability by the algorithm of Aho and others, and it builds the pairs of Lemma~\ref{lem:pairs} and the assignment of
Proposition~\ref{prop:suff} for random tight sets.

\section{Questions}

\begin{enumerate}
\item[1.] For trees without a root one has to replace sets of three taxa by sets of four, and the number $2$ in \eqref{eq:thin} by $3$. Is
a set of four taxa resolvable by $\cS$ if and only if it is contained in $V(Q)$ for a set $Q$ of four-element subsets of members with
$|V(Q)|=|Q|+3$ and $|V(Q')|\ge|Q'|+3$ for all nonempty $Q'\subseteq Q$? The theorem of Gr\"unewald \cite{G} takes the place of
Lemma~\ref{lem:thin}, but we do not know what could take the place of Lemma~\ref{lem:graph}.
\item[2.] Can one decide in polynomial time whether $\cS$ is a grove? By Lemma~\ref{lem:classes}(d) it is not a grove if and only if there is a partition with a cross triple
such that every class is contained in $\LL(\cS_j)$ for some block $\cS_j$.
\item[3.] For a strictly informative grove one topology assignment is enough for all partitions. Is this true for every grove and all of its partitions that have cross triples?
\end{enumerate}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}